\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,geometry,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\D}{\mathsf D}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathcal R}
\newcommand{\Si}{\operatorname{Si}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\pos}[1]{\left(#1\right)_+}
\title{Sharp Critical Resource Laws for Spectral Certification at a Geometric Transition}
\author{Atsuo Sadahiro\\\normalsize Independent Researcher\\\normalsize ORCID: \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{14 December 2026 \quad Version 1.0.0}
\hypersetup{pdftitle={Sharp Critical Resource Laws for Spectral Certification at a Geometric Transition},pdfauthor={Atsuo Sadahiro}}
\begin{document}
\maketitle
\begin{abstract}
We study fixed-risk spectral certification using independent conditional binary Fourier observations of an unknown probability law on a bounded, signed spectrum. The cost of an observation at time $t$ is $\max(1,t)^\alpha$, with fixed $2<\alpha\leq6$. In a near-pure regime, an earlier strict geometric transition separates two minimax budget orders, leaving the critical point and its shrinking neighborhood unresolved. Let $R=\tau/\delta\to\infty$ denote the ratio of contamination allowance to resolution, $c=(1-3r)R$ the geometric coefficient, and $q=(\alpha-2)/\alpha$. Under $\tau R^{\alpha-1}=O(1)$, we establish a two-sided crossover as $c\to1/2$: on the lower side the budget is of order $\delta^{-2}/\max(1/2-c,R^{-q})^2$, and on the upper side it is of order $\delta^{-2}\max((c-1/2)R,R^{2/\alpha})^{\alpha-2}$. At equality both give $\delta^{-2}R^{2q}$. The lower bound uses common finite spectral pairs with controlled moment-repair defects and variance buffers. A two-scale detector aligns a harmonic truncation deficit at the physical endpoint and adds a small, localized Fej\'er penalty. Its upper bound uses a deterministic schedule of actual binary observations. The same orders hold for uniformly bounded expected budgets and for sufficiently small, possibly history-dependent, conditional mean bias. These are order results in a specified classical observation model, not coherent quantum query bounds or hardware cost estimates.
\end{abstract}

\section{Model and critical resource laws}
\label{sec:model}
Let $\mu$ be a probability measure on $[-1,1]$. The known parameters are $r\in[1/4,1/3]$, $0<\delta<r$, $0<\tau<1/2$, and the fixed cost exponent $2<\alpha\leq6$. Write $a=r-\delta$. The two composite hypotheses are
\begin{equation}\label{eq:hyp}
\mathcal A=\{\mu:\mu([-a,a])\geq1-\tau\},\qquad
\mathcal B=\{\mu:\mu(\{|x|\geq r\})=1\}.
\end{equation}
At each shot choose time $t\geq0$ and phase $\phi\in\mathbb R$. Conditional on the past and this action, $Y\in\{-1,1\}$ has mean
\begin{equation}\label{eq:oracle}
 m_\mu(t,\phi)=\int\cos(tx+\phi)\dd\mu(x),\qquad
 P_\mu(Y=y\mid t,\phi,\text{past})=\tfrac{1+y m_\mu(t,\phi)}2.
\end{equation}
The price is $P(t)=\max(1,t)^\alpha$. This is a causal kernel with fresh binary draws, not an assumption of independence conditional on future adaptive actions. The observer may randomize and stop; the deterministic budget bound holds along every execution path, including all seeds. Fix $0<e<1/2$; the worst-case errors under both hypotheses must be at most $e$. Denote the infimum of such pathwise budgets by $B_e$. Time and phase are calibrated and unrestricted; visibility is ideal. Classical arithmetic and fresh-state preparation costs are excluded.

We consider $\delta,\tau\to0$, $R=\tau/\delta\to\infty$, and introduce
\begin{equation}\label{eq:params}
\begin{gathered}
 s=1-3r,\qquad c=sR,\qquad q=\frac{\alpha-2}{\alpha},\\
 d_-=\pos{1/2-c},\qquad d_+=\pos{c-1/2},\\
 h=\max(|c-1/2|,R^{-q}).
\end{gathered}
\end{equation}
Assume $c\to1/2$ and $\tau R^{\alpha-1}\leq M$ for a fixed finite $M>0$. This includes $\tau\asymp\delta^\gamma$, $(\alpha-1)/\alpha\leq\gamma<1$. The notation $\asymp$ means two-sided comparison by positive constants, allowed to depend on fixed $\alpha,e,M$, not on the shrinking slack. More precisely, for each fixed triple $(\alpha,e,M)$ there are $R_0<\infty$ and a fixed $\rho>0$ such that the comparisons hold uniformly for $R\geq R_0$, $|c-1/2|\leq\rho$, and $0<\tau\leq M R^{-(\alpha-1)}$ within the model. The proof below permits the conservative neighborhood $\rho=2^{-25}$, with $R_0$ increased as needed. Appendix~\ref{app:threshold} gives an explicit sufficient value of $R_0$ for these order comparisons. The finite sufficient detector conditions in Section~\ref{sec:gap} are not necessary conditions or a sharp numerical budget threshold. No uniformity as $\alpha\downarrow2$ or $e\downarrow0$ is asserted.

\begin{theorem}[Sharp local crossover]\label{thm:main}
Under these assumptions,
\begin{equation}\label{eq:main}
B_e\asymp\begin{cases}
\delta^{-2}\max(d_-,R^{-q})^{-2}, &c\leq1/2,\\[2pt]
\delta^{-2}\max(d_+R,R^{2/\alpha})^{\alpha-2}, &c>1/2.
\end{cases}
\end{equation}
The lower bounds apply to arbitrary causal policies. A deterministic nonadaptive schedule attains the stated upper bounds; its maximum time is $O(R)$.
\end{theorem}

At $c=1/2$, the order is $\delta^{-2}R^{2q}$. The crossover has width of order $R^{-q}$ in the coefficient $c$. For example, when $\alpha=4$ and $\tau\asymp\delta^{3/4}$, the critical order is $\delta^{-9/4}$; if $|c-1/2|\asymp\delta^\eta$ with $\eta>0$, the lower-side exponent is $2+\min(2\eta,1/4)$ and the upper-side exponent is $5/2-\min(2\eta,1/4)$. The previous strict-margin orders, $\delta^{-2}$ and $\delta^{-2}R^{\alpha-2}$ in that power-law regime, are reported in \cite{p2}. The new theorem concerns the shrinking layer, including equality; it does not assert a limiting optimal multiplicative constant.

The proof is self-contained: Sections~\ref{sec:lower}--\ref{sec:pair} construct and evaluate common hard pairs, Sections~\ref{sec:align}--\ref{sec:schedule} construct a uniform separating statistic and implement it by actual observations, and Section~\ref{sec:ext} treats two budget and observation extensions. The exact-repair outer construction and the adaptive affinity argument are reproduced from the approved local manuscript underlying \cite{p2}, while the incomplete repair and the endpoint-aligned penalty are the new critical-layer ingredients.

\section{Information bound for a common pair}\label{sec:lower}
For binary sign distributions $P,Q$, put $H(P,Q)=1-\sum_y\sqrt{P(y)Q(y)}$. For means $m+\Delta/2,m-\Delta/2$, rationalizing the square-root differences in $H=\tfrac12\sum_y(\sqrt P-\sqrt Q)^2$ gives
\begin{equation}\label{eq:hell}
 H\leq\frac{\Delta^2}{4(1-m^2)}\qquad (|m|<1).
\end{equation}
Indeed each squared denominator after rationalization is at least the sum of the two probabilities. At $|m|=1$ the laws coincide. The loss cannot increase under a common stochastic channel, by Cauchy--Schwarz at each output.

\begin{lemma}[Adaptive affinity]\label{lem:aff}
For a fixed pair $A\in\mathcal A,B\in\mathcal B$, suppose that the single-shot losses obey $H_{t,\phi}\leq J P(t)$ at all legal actions. Then every admissible pathwise budget satisfies
\begin{equation}\label{eq:aff}
 B_e\geq\frac{1-2\sqrt{e(1-e)}}{J}.
\end{equation}
\end{lemma}
\begin{proof}
Put all classical randomization in a common tape, independent of the unknown law. Fix the tape. At a shared history both laws prescribe the same action; cost at least one bounds the tree depth by the integer part of the budget. Induct on the remaining depth: the continuation affinity at a shared node of remaining budget $b$ is at least $1-Jb$. If $Jb\geq1$ this is trivial; otherwise an action of cost $p\leq b$ gives at least $(1-Jp)(1-J(b-p))\geq1-Jb$. Branches with zero transition-probability product contribute zero; no future action is conditioned on. Terminal records have affinity one when shared. Integration over the common tape preserves the lower bound for the joint record. Data processing to the decision bounds its affinity above by $2\sqrt{e(1-e)}$. For errors $e_i\leq e$, write $e_i=\sin^2\theta_i$ with $0\leq\theta_i\leq\arcsin\sqrt e<\pi/4$; the decision affinity is $\sin(\theta_1+\theta_2)$. This proves \eqref{eq:aff}.
\end{proof}

A magnitude atom at $v\geq0$ is lifted to equal masses at $v$ and $-v$. The resulting symmetric laws have phase-$\phi$ means equal to their phase-zero means times $\cos\phi$. This is a common binary channel, so it suffices to bound the phase-zero loss. As a baseline, use the symmetric point pair at $a$ and $r$. The square-root probability vector at mean $\cos\theta$ is $(|\cos(\theta/2)|,|\sin(\theta/2)|)$, a $1/2$-Lipschitz map. Hence $H\leq(t\delta)^2/8$, and $H/P(t)\leq\delta^2/8$. Lemma~\ref{lem:aff} yields $B_e\gtrsim\delta^{-2}$.

\section{A three-node repair with a controllable defect}\label{sec:pair}
Use $\D_x$ for a unit atom at $x$, and $\R$ for reflection through zero. To treat both sides uniformly, introduce $0<u\leq1/4$, $uR\geq1024$, and
\begin{equation}\label{eq:T}
\begin{split}
 K&=64/u,\qquad L=K/R,\qquad z=\delta/L,\qquad p=u\tau/4,\\
 T&=(-3z-2z^2)\D_0+(4z+4z^2)\D_{L/2}+(-z-2z^2)\D_L,\\
 N_0&=\D_{-\delta}-\D_0+T,\qquad F_0=-\R T+Q(\D_{-S}-\D_S).
\end{split}
\end{equation}
There are two choices of $S,Q$ (the repair mass $Q$ is distinct from the filter used later):
\begin{align}
\text{incomplete:}\quad&S=(1/2-u/4)/R,\quad Q=(1-u)\tau,
 &&c\geq1/2-u/4;\label{eq:incomp}\\
\text{exact:}\quad&S=(1/2+u)/R,\quad Q=\delta/(2S),
 &&c\geq1/2+u.\label{eq:exact}
\end{align}
In the incomplete case $\kappa:=\delta-2QS=\delta(3u/2-u^2/2)$; in the exact case $\kappa=0$.

\begin{lemma}[Admissible common pair]\label{lem:pair}
Translate $N_0$ by $r$ and $F_0$ by $3r$ and sum them into a signed measure $Z$. Its Jordan parts have equal mass $M_0$. Define magnitude laws
\begin{equation}\label{eq:pair}
 A=\frac{1-p}{M_0}Z_++p\D_{r+1/R},\qquad
 B=\frac{1-p}{M_0}Z_-+p\D_{r+1/R}.
\end{equation}
For sufficiently large $R$ and small $\tau$, their symmetric lifts belong to $\mathcal A,\mathcal B$. In local coordinates $N_0$ has moments of orders $0,1,2$ all zero, and $F_0$ has moments $(0,\kappa,\delta^2)$. Their folded sum under $x\mapsto |x|$ is $\D_\delta-\D_0$.
\end{lemma}
\begin{proof}
The three moments of $T$ are $(0,\delta,-\delta^2)$ by substitution into \eqref{eq:T}. Reflection reverses odd moments. The odd repair $Q(\D_{-S}-\D_S)$ folds to zero, as do the two folded copies of $T$ in the sum. This proves the moment assertions.

We have $L\leq1/16$, $\delta,S\leq L$, $S\leq s$, and the two translated clusters are disjoint since $r\geq1/4$; both lie in $[0,1]$. All atoms except the positive unit atom at $a$ lie at or above $r$. The coefficient at $r$ is at most $-1$. The padding point lies in $[r,1]$ for large $R$. Let $D=\TV(T)=8z(1+z)\leq16z\leq u\tau/4$, using $z=u\tau/64$. Mass cancellation gives equal Jordan masses, and $1\leq M_0\leq1+D+Q$ by the triangle inequality for total variation. In the incomplete case, $D+Q+p\leq(1-u/2)\tau$; in the exact case, $Q=\tau/(1+2u)$ and $\tau-Q\geq(4/3)u\tau$, so again $D+Q+p\leq\tau$. Thus $W=(1-p)/M_0\geq1-\tau\geq1/2$. Law $A$ has at least $W$ at $a$; law $B$ at least $W$ at $r$; both have at least $p$ at the common padding. Their lifts preserve magnitude support, proving admissibility.
\end{proof}

\begin{lemma}[Uniform all-action loss]\label{lem:loss}
For the fixed pair in Lemma~\ref{lem:pair}, the loss per price satisfies
\begin{equation}\label{eq:J}
 J:=\sup_{t,\phi}H_{t,\phi}/P(t)\ \leq\ C\delta^2\left[(uR)^{-(\alpha-2)}+(\kappa/\delta)^2+\tau/u\right].
\end{equation}
The constant is independent of the repair parameter and the shrinking geometric slack.
\end{lemma}
\begin{proof}
Put $\theta=tr$, $v=t/R$, $w=t\delta=\tau v$. Let $C_N+iS_N=W\int e^{itx}\dd N_0(x)$ and define $C_F+iS_F$ analogously. Folding gives $C_F=-C_N+E$, with $E=W(\cos w-1)$. The difference of the phase-zero means is
\begin{equation}\label{eq:fourier}
\Delta=4\cos\theta\sin^2\theta C_N-\sin\theta S_N-\sin(3\theta)S_F+\cos(3\theta)E.
\end{equation}
Their midpoint is $m=(W/2)[\cos(\theta-w)+\cos\theta]+p\cos(\theta+v)+(1-W-p)z_0$, $|z_0|\leq1$. Removing the specified masses is legitimate even if other atoms coincide with the padding. Since $W/2\geq p$, using $1-m^2\geq1-|m|$ and $1-|\cos x|\geq\sin^2 x/2$ gives
\begin{align}
1-m^2&\geq W\sin^2\theta/4,\label{eq:floor1}\\
1-m^2&\geq(p/2)(1-|\cos v|),\label{eq:floor2}\\
1-m^2&\geq W(1-|\cos(w/2)|).\label{eq:floor3}
\end{align}
The second inequality uses $\sin^2\theta+\sin^2(\theta+v)\geq1-|\cos v|$; the third averages the two principal cosines first.

At $t=0$ the laws coincide. If $|m|=1$, both means equal that endpoint, so $H=0$ and no quotient is used. Otherwise let $A_t=|C_N|+|S_N|+|S_F|$. Write $X$ for the first three terms of \eqref{eq:fourier} and $Z=\cos(3\theta)E$ for the last. The triple-angle identity gives $|X|\leq4|\sin\theta|A_t$. By \eqref{eq:hell}, $H\leq (X^2+Z^2)/[2(1-m^2)]$. If $\sin\theta=0$ the first summand is zero; otherwise \eqref{eq:floor1} bounds it by $32 A_t^2/W\leq64 A_t^2$. For $0<v\leq1$, $1-|\cos v|\geq v^2/4$ and $|E|\leq w^2/2$, so \eqref{eq:floor2} bounds the second summand by $w^4/(pv^2)=4\tau^3v^2/u$. For $v\geq1$ set $z_1=|\cos(w/2)|$. If $z_1=1$ then $E=0$ and the second summand vanishes. Otherwise \eqref{eq:floor3} and $(\cos w-1)^2=4(1-z_1)^2(1+z_1)^2$ bound it by $2W(1-z_1)(1+z_1)^2\leq8(1-z_1)\leq w^2$. No division by a vanishing floor is needed.

The first absolute offset moments of $N_0,F_0$ are at most $17\delta$, since $DL\leq16\delta$ and $2QS\leq\delta$. The third absolute moments are at most $17\delta L^2$ as $\delta,S\leq L$. From $|e^{iy}-1|\leq|y|$ and the sine bound, $A_t\leq51\tau v$. Expand the exponential for $N_0$ through degree two and the sine for $F_0$ through degree one. The remainders are at most $|tx|^3/6$ for real arguments. Lemma~\ref{lem:pair} then gives $A_t\leq51\tau K^2v^3+|\kappa| Rv$. Combining these bounds,
\[
 A_t\leq51\tau\min(v,K^2v^3)+(|\kappa|/\delta)\tau v.
\]
For $0<v\leq1$ the loss is bounded by a constant times
$\tau^2\min(v^2,K^4v^6)+((\kappa/\delta)^2\tau^2+\tau^3/u)v^2$.
For $v\geq1$ it is at most $C\tau^2v^2$. The elementary envelopes
\begin{equation}\label{eq:envelopes}
\begin{split}
 \sup_{v\geq0}\frac{\min(v^2,K^4v^6)}{\max(1,Rv)^\alpha}&\leq R^{-\alpha}K^{\alpha-2},\\
 \sup_{v\geq0}\frac{v^2}{\max(1,Rv)^\alpha}&\leq R^{-2}
\end{split}
\end{equation}
follow as follows. For $0\leq v\leq1/R$, the first numerator is at most $K^4 R^{-6}\leq R^{-\alpha}K^{\alpha-2}$, using $K\leq R$ and $\alpha\leq6$. On $[1/R,1/K]$ its quotient is $R^{-\alpha}K^4 v^{6-\alpha}$, nondecreasing; on $[1/K,\infty)$ it is $R^{-\alpha}v^{2-\alpha}$, decreasing. The second quotient increases up to $1/R$ and decreases thereafter. For the actual loss at $v\geq1$, the quotient is at most $C\tau^2R^{-\alpha}$, already within the first envelope after multiplication by $\tau^2$. Substituting $K=64/u$ and $\tau=R\delta$ proves \eqref{eq:J}, including every phase by the common channel. The pair is not changed with time, phase, history or seed.
\end{proof}

\paragraph{Lower bound in Theorem~\ref{thm:main}.}
Use the incomplete repair with $u=\max(R^{-q},\tau^{1/3},4d_-)$. Uniformly in the stated neighborhood, $u\leq1/4$ for sufficiently large $R$, $c\geq1/2-u/4$, and $uR\geq R^{2/\alpha}\geq1024$. Along a shrinking-layer sequence $u\to0$ as well. By $(\alpha-1)/3>q$ (equivalent to $\alpha^2-4\alpha+6>0$), the near-pure bound implies $\tau^{1/3}=o(R^{-q})$. Each of the three terms in \eqref{eq:J} is $O(u^2)$: $u^\alpha R^{\alpha-2}\geq1$, $|\kappa|/\delta\leq3u/2$, $\tau\leq u^3$. Lemma~\ref{lem:aff} proves $B_e\gtrsim\delta^{-2}/\max(d_-,R^{-q})^2$, including the upper-side sublayer $d_+\leq R^{-q}$.

If $c>1/2$ and $d_+\geq R^{-q}$, use the exact repair with $u=d_+$. The second term of \eqref{eq:J} disappears. The last is negligible relative to the first, since
\[
 \frac{\tau/u}{(uR)^{-(\alpha-2)}}=\tau R^{\alpha-2}u^{\alpha-3}\leq M R^{-1}u^{\alpha-3}=o(1).
\]
For $\alpha\geq3$ use $u\leq1$; for $2<\alpha<3$ use $u\geq R^{-q}$ so that the right side is at most $M R^{-1+q(3-\alpha)}$, which tends to zero. The adaptive lower bound is $\gtrsim\delta^{-2}(d_+R)^{\alpha-2}$. At the dividing scale both expressions are $\delta^{-2}R^{2q}$. This establishes the full lower half of \eqref{eq:main}.

\section{Aligning the maximum truncation deficit}\label{sec:align}
For the upper bound write $x$ for the magnitude of the signed energy, $0\leq x\leq1$, $b=\pi/(2r)$, and $f(x)=\cos(bx)$. For $-1\leq y\leq1$, introduce
\begin{align}
 Q_n(y)&=\frac8\pi\sum_{j=1}^n\frac{\sin^2(j\arcsin y)}{4j^2-1},\qquad F_n(y)=y+Q_n(y),\label{eq:Q}\\
 E_n(\vartheta)&=\frac8\pi\sum_{j>n}\frac{\sin^2(j\vartheta)}{4j^2-1},\quad0\leq\vartheta\leq\pi/2.\label{eq:tail}
\end{align}
The absolutely convergent Fourier series of $|\sin\vartheta|$, obtained by integrating against $\cos(2j\vartheta)$ on $[0,\pi]$, gives $|y|=Q_n(y)+E_n(\arcsin |y|)$. In detail, the constant coefficient is $2/\pi$, and the nonconstant coefficients are $-4/[\pi(4j^2-1)]$; the telescoping identity $\sum_{j\geq1}(4j^2-1)^{-1}=1/2$ converts the series into the sine-square sum. In particular $0\leq Q_n(y)\leq|y|$, $F_n(y)\leq0$ for $y\leq0$, and $y\leq F_n(y)\leq2y$ for $y\geq0$.

\begin{lemma}[A unique scaling maximum]\label{lem:root}
The function $I(z)=\int_1^\infty\sin^2(zy)y^{-2}\dd y$ for $z\geq0$ has a unique global maximum at $z_*$, where $1/2<z_*<1$ and $\Si(2z_*)=\pi/2$. Moreover $I(z_*)>2/3$.
\end{lemma}
\begin{proof}
Substitute $u=zy$ and integrate by parts to obtain, for $z>0$,
\begin{equation}\label{eq:I}
 I(z)=\sin^2z+z[\pi/2-\Si(2z)],\quad I'(z)=\pi/2-\Si(2z),\quad I''(z)=-\frac{\sin(2z)}z.
\end{equation}
Here $\Si(v)=\int_0^v\sin t/t\dd t$. The Dirichlet integral equals $\pi/2$: insertion of $e^{-\lambda t}$ for $\lambda>0$ yields $\arctan(1/\lambda)$ by differentiating in the sine frequency and integrating back; uniform Dirichlet tail bounds justify taking $\lambda\downarrow0$. Thus $I'(0+)=\pi/2$, and $I'$ strictly decreases on $(0,\pi/2)$. At $z=1$, $I'(1)<0$ and $I(1)>2/3$ by alternating-series bounds. For specificity, use $3.14159<\pi<3.14160$, consecutive partial sums through $k=3,4$ of $\sum_{k\geq0}(-1)^k2^{2k+1}/[(2k+1)(2k+1)!]$ for $\Si(2)$, and the first four terms of the sine series at $1$ for a lower bound on $\sin1$. These give the two strict signs by rational arithmetic. The $\pi$ bounds follow from the alternating arctangent series in Machin's identity. Since $I'(1/2)=\pi/2-\Si(1)\geq\pi/2-1>0$, there is a unique maximum on $[0,\pi/2]$, with $1/2<z_*<1$. On $[\pi/2,\pi]$ the function is convex. For $z\geq\pi$, integration by parts in the cosine tail gives $|\int_1^\infty\cos(2zy)y^{-2}\dd y|\leq1/z$, hence $I(z)\leq1/2+1/(2\pi)<2/3$. Both endpoints of the convex interval are strictly below the first maximum. This proves global uniqueness. At the maximum, $I(z_*)=\sin^2 z_*$.
\end{proof}

\begin{lemma}[Half-integer tail alignment]\label{lem:align}
With $\vartheta_s=bs$, choose a rational $\widehat a$ with $|\widehat a-z_*/\vartheta_s|\leq1/4$, set $n=\lfloor\widehat a\rfloor$ and $m=n+1/2$. For $c\in[1/4,3/4]$, $R\geq1344$, we have $m\asymp R$, $m\geq R/21\geq64$, and
\begin{equation}\label{eq:align}
 \sup_{0\leq\vartheta\leq\pi/2}E_n(\vartheta)\leq E_n(\vartheta_s)+130/m^3,
 \qquad E_n(\vartheta_s)\geq1/(3m).
\end{equation}
Also $\frac{\dd}{\dd\vartheta}F_n(\sin\vartheta)\geq1/2$ on $[0,\vartheta_s]$.
\end{lemma}
\begin{proof}
For $0\leq z\leq D=16$ put $g_z(y)=\sin^2(zy)y^{-2}$. Differentiation gives $\int_1^\infty|g_z''(y)|\dd y\leq2D^2+2D+2$. The nodes $j/m$, $j>n$, are midpoints of cells of length $1/m$ tiling $[1,\infty)$. On a cell of length $l$, integrating the expansion about its midpoint with integral remainder bounds the midpoint error by $(l^2/8)\int_{\rm cell}|g''|$; the linear term integrates to zero and the triangular remainder kernel is bounded by $l^2/8$. Summing the bounds is valid by integrability. Also $4j^2-1\geq3j^2$, and midpoint Jensen for $y^{-4}$ gives $\sum_{j>n}j^{-4}\leq1/(3m^3)$. Replacing the denominator in $m E_n$ by $4j^2$ thus changes it by at most $2/(9\pi m^2)$. Consequently
\begin{equation}\label{eq:mid}
 |m E_n(z/m)-(2/\pi)I(z)|\leq64/m^2 \quad(0\leq z\leq16).
\end{equation}
The stated constant follows from $(2/\pi)(2D^2+2D+2)/8+2/(9\pi)<64$.

For $16/m\leq\vartheta\leq\pi/2$, the constant part of the sine-square tail telescopes exactly, and Abel summation of the cosine tail uses $|\sum_{j=a}^b e^{2ij\vartheta}|\leq1/\sin\vartheta$. Thus
\begin{equation}\label{eq:osc}
 m E_n(\vartheta)\leq1/\pi+\frac1{\pi(m+1)\sin\vartheta}\leq1/\pi+1/32.
\end{equation}
Here $4(n+1)^2-1=4m(m+1)$ and $\sin\vartheta\geq2\vartheta/\pi$. The rounded choice gives $|m\vartheta_s-z_*|\leq3\vartheta_s/4$ and $n\vartheta_s\leq z_*+\vartheta_s/4$. Since $4<b<7$, $\vartheta_s\leq21/(4R)$; hence $1/4\leq m\vartheta_s<2$, $m\geq1/(4\vartheta_s)\geq R/21$, and $\vartheta_s\leq2/m$. By $|I''|\leq2$ and $I'(z_*)=0$, the maximum loss at $m\vartheta_s$ is at most $9/(4m^2)$. Combining \eqref{eq:mid} twice with this loss gives the first claim on the compact scaled interval; $128+9/(2\pi)<130$. Outside it \eqref{eq:osc} is strictly below $m E_n(\vartheta_s)$: for $m\geq64$, $4/(3\pi)-66/m^2>1/\pi+1/32$ and also $>1/3$. This proves both claims in \eqref{eq:align}. Finally $n\vartheta_s\leq z_*+\vartheta_s/4<\pi/2$, so every $j\leq n$ satisfies $2j\vartheta<\pi$ on the indicated segment. The derivative of every retained sine-square term is nonnegative, so $F_n(\sin\vartheta)$ has derivative at least $\cos\vartheta\geq1/2$.
\end{proof}

For computable known parameters the unique root and the ratio $z_*/\vartheta_s$ can be approximated to the required accuracy by certified interval refinement. The exact comparison of this ratio to an integer is unnecessary: the rational approximate ratio is rounded instead. The rule preserves the constant $130$ even at near-integer ratios. For arbitrary known real parameters it is a mathematical choice, not a claim of finite-bit computability. A fixed decimal approximation is not sufficient at arbitrarily large $R$.

\section{A localized endpoint penalty and a global gap}\label{sec:gap}
For an integer $N\geq2$, the Fej\'er kernel is $K_N(v)=\sin^2(Nv/2)/(N\sin^2(v/2))$, continuously extended at multiples of $2\pi$. Define, for $0\leq x\leq\pi$,
\begin{equation}\label{eq:W}
 U_N(x)=\int_0^x\sin u[K_N(u-1)+K_N(u+1)]\dd u,\qquad
 W_N(x)=\frac{U_N(x)}{U_N(1)}\left(\frac{\cos x-\cos r}{\cos1-\cos r}\right)^2.
\end{equation}
The constants $1$ in this formula are angles in radians and coincide with the magnitude endpoint of the normalized spectrum.
\begin{lemma}[Endpoint penalty]\label{lem:W}
Uniformly in $r\in[1/4,1/3]$ and $N\geq2$, on $[0,1]$
\begin{equation}\label{eq:Wbounds}
 \begin{gathered}
 W_N(1)=1,\quad 0\leq W_N(x)\leq1-\tfrac1{128}\min(1,N(1-x)),\\
 W_N(x)\leq\tfrac{25}{4}(x-r)^2,\qquad |W_N'(x)|\leq23N.
 \end{gathered}
\end{equation}
Moreover $W_N$ extends to an even cosine polynomial of degree at most $N+2$, with nonconstant coefficients $|w_j|\leq C/j$ for an absolute constant $C$.
\end{lemma}
\begin{proof}
The kernel is nonnegative, at most $N$, has period $2\pi$ and integral $2\pi$ over a period by its finite Fourier expansion. Therefore $U_N$ increases on $[0,\pi]$ and $U_N(1)\leq4\pi$. For $u\in[1-1/N,1]$, $|\sin(N(u-1)/2)|\geq N|u-1|/4$ and $|\sin((u-1)/2)|\leq |u-1|/2$, so $K_N(u-1)\geq N/4$ (also at $u=1$). Since $\sin u\geq23/48$, we have $U_N(1)\geq23/192>1/10$ and $U_N(1)-U_N(x)\geq(23/192)\min(1,N(1-x))$. Division by $U_N(1)\leq4\pi$ gives a normalized deficit at least $\min(1,N(1-x))/128$.

The squared factor belongs to $[0,1]$ on $[0,1]$ because $2\cos r\geq1+\cos1$. The denominator magnitude is at least $17/18-13/24=29/72>2/5$. The cosine Lipschitz inequality gives the quadratic bound in \eqref{eq:Wbounds}. Differentiation bounds the normalized integral derivative by $20N$ and the squared-factor derivative by $5$ on this interval. The product rule gives $20N+5\leq23N$. The shifted kernel sum is an even cosine polynomial in $u$ of degree $N-1$. Integration with $\sin u\dd u$ is polynomial integration in $\cos u$, increasing degree at most one; the squared factor adds two. The normalized integral and the squared factor both have uniformly bounded variation and sup norm on $[0,\pi]$. Integration by parts in the cosine coefficient formula for their product yields $|w_j|\leq C/j$.
\end{proof}

Choose $n$ as in Lemma~\ref{lem:align}, and an integer $N\geq2$ with $Ns\leq1/256$ (specified below). Along the shrinking layer the chosen $N\to\infty$ and $N/R\to0$. Set
\begin{equation}\label{eq:G}
 v_s=\sin(bs),\qquad A_s=F_n(v_s),\qquad G(x)=F_n(f(x))-A_s W_N(x).
\end{equation}
We have $A_s\asymp s\asymp R^{-1}$. All functions here are used as even functions of the original signed energy.
\begin{lemma}[Uniform pointwise and expectation gaps]\label{lem:gap}
Suppose $c\in[1/4,3/4]$, $R\geq1344$, $\delta\leq1/128$, $N\geq2$ and $Ns\leq1/256$. Then
\begin{align}
G(x)&\leq0 &&(r\leq x\leq1),\label{eq:gapB}\\
G(x)&\geq b\delta-58\delta^3-88s\delta^2 &&(0\leq x\leq r-\delta),\label{eq:gapA}\\
G(x)&\geq-2v_s+Ns^2/64-130/m^3 &&(0\leq x\leq1).\label{eq:gapall}
\end{align}
Hence $\E_B G\leq0$ for all $B\in\mathcal B$, while for every $A\in\mathcal A$,
\begin{equation}\label{eq:gap}
 \E_A G\geq b\delta(1-2c)+\frac{\delta N}{1024R}-\delta\mathcal E,
\end{equation}
where $\mathcal E=7\tau+58\delta^2+88s\delta+1203930/R^2$.
\end{lemma}
\begin{proof}
Here $4<b<7$, $s\leq1/256$, and $2s\leq A_s\leq 2bs\leq14s$ by \eqref{eq:Q} and the sine bounds. On $[r,3r]$, $f\leq0$ and $F_n(f)\leq0$. On $[3r,1]$, $f=\sin(b(x-3r))$ and Lemma~\ref{lem:align} bounds the derivative of $F_n(f)$ below by $b/2$. The penalty derivative has magnitude at most $46bsN<b/2$. Thus $G$ increases on that segment to $G(1)=0$, giving \eqref{eq:gapB}.

For $x\leq r-\delta$, put $y=r-x\geq\delta$. For $\delta\leq y\leq1/16$, the sine Taylor bound and \eqref{eq:Wbounds} yield $G\geq by-58y^3-88sy^2$. This polynomial is increasing there, since $b-174y^2-176sy>0$. For $y\geq1/16$, $by\leq\pi/2$ and $\sin(by)\geq b/32\geq1/8$, so $G\geq1/8-14s>7/128\geq b\delta$. This establishes the positive low-window bound \eqref{eq:gapA}.

For $x\leq3r$, $F_n(f)\geq-\sup E_n$ and $W_N(x)\leq1-Ns/128$. By Lemma~\ref{lem:align}, $A_s=2v_s-E_n(\vartheta_s)$, and $A_s\geq2s$, we obtain \eqref{eq:gapall}. For $x\geq3r$, $F_n(f)\geq0$, hence $G\geq-A_s=-2v_s+E_n(\vartheta_s)$. The positive term $E_n(\vartheta_s)\geq1/(3m)\geq bs/6\geq2s/3$ dominates $Ns^2/64$, proving the same bound there. The global lower bound is negative, since $\sin(bs)\geq2s$ and $Ns\leq1/256$. Thus the worst allowed contamination in the expectation bound is $\tau$. Multiply \eqref{eq:gapA} by $1-\tau$ and \eqref{eq:gapall} by $\tau$; then use $v_s\leq bs$, $s=c/R$, $\tau=R\delta$, $c^2/64\geq1/1024$ and $m\geq R/21$. Bounding the loss of the low-window term by $b\delta\tau\leq7\delta\tau$ gives \eqref{eq:gap} with $130\cdot21^3=1203930$. This is a bound for all probability measures, not only finite pairs.
\end{proof}

Choose the explicit sufficient degrees
\begin{equation}\label{eq:N}
 N=\begin{cases}
 \lceil R^{2/\alpha}\rceil,&c\leq1/2,\\
 \lceil32768\max(R^{2/\alpha},d_+R)\rceil,&c>1/2.
 \end{cases}
\end{equation}
In the fixed neighborhood $\rho=2^{-25}$, take $R$ so large that $R^{-q}\leq\rho$, $1/R\leq\rho$. Then $Ns\leq(3/4)(32768+1)\rho<1/256$, uniformly. Also $\mathcal E=o(R^{-q})$ uniformly, using $\tau\leq MR^{-(\alpha-1)}$ and $\delta=\tau/R$. In particular $\mathcal E\leq N/(2048R)$ for all sufficiently large $R$. Consequently the gain in \eqref{eq:gap} is at least $\delta N/(2048R)$. On the lower side $b\delta(1-2c)\geq8\delta d_-$ and $N/R\geq R^{-q}$. On the upper side the negative term is bounded below by $-14\delta d_+$ and $d_+\leq N/(32768R)$, leaving at least $\delta N/(16384R)\geq2\delta h$. Therefore the concrete choice $g=\delta h/2048$ satisfies
\begin{equation}\label{eq:separation}
 \inf_{A\in\mathcal A}\E_A G\geq g,\qquad \sup_{B\in\mathcal B}\E_B G\leq0.
\end{equation}
These constants and degree choices are deliberately conservative sufficient conditions; they do not specify a sharp leading constant or a practical finite budget. No direct measurement of the synthesized statistic $G$ has been assumed.

\section{A deterministic two-scale observation schedule}\label{sec:schedule}
\paragraph{Short-time screen.} Estimate $m_1=\E(\cos x-\cos r)$ with phase-zero time-one shots and error at most $\delta/4$ with probability $1-e/3$, using $O(\delta^{-2})$ shots by Chebyshev. Write $k_r=\cos r-\cos1>0$. If the estimate is $>\delta$, declare $\mathcal A$; if it is $<-\tau k_r-\delta$, declare $\mathcal B$; otherwise continue. On the successful screen event both terminal decisions are correct, since $m_1\geq-\tau k_r$ under $\mathcal A$ and $m_1\leq0$ under $\mathcal B$. Moreover for either fixed law continuing on a successful screen,
\begin{equation}\label{eq:screen}
 \E |x-r|\leq C(\delta+\tau)=C d,\qquad d=\delta+\tau.
\end{equation}
Indeed $|\cos x-\cos r|\geq |x-r|/32$ on $[0,1]$ (integrate $\sin u\geq2u/\pi$). Under $\mathcal B$ the response is nonpositive. Under $\mathcal A$ the negative part has expectation at most $\tau k_r$, and the positive part is bounded by the continuing screen upper estimate plus $\delta/4$ and that negative part. These bounds concern the fixed true law, not a posterior law. In particular, if that law admits any successful continuing screen history, the nominal bound \eqref{eq:screen} holds for it; no reweighting of the unknown spectrum by the screen is needed. For ideal draws the later predetermined observations remain fresh conditional on such a history.

\paragraph{Actual harmonics.} The term $f$ uses time $b$. For the $j$-th term in \eqref{eq:Q} use a phase-zero observation $Y$ at time $2jb$ and $X_j=1-(-1)^jY\in\{0,2\}$. The identity $\cos(2j\arcsin(\cos bx))=(-1)^j\cos(2jbx)$ gives $\E X_j=2\E\sin^2(j\arcsin f(x))$. In fact the pointwise sine-square is $\sin^2(jb(x-r))$. Since $\sin^2 u\leq\min(1,|u|)$ and $X_j^2=2X_j$, \eqref{eq:screen} gives
\begin{equation}\label{eq:rare}
 \E X_j^2\leq C\min(1,jd).
\end{equation}
Its coefficient in the estimator of $G$ is $4/[\pi(4j^2-1)]$. The penalty uses ordinary phase-zero times $j\leq N+2$, coefficients $-A_s w_j$; the constant coefficient is known without a shot. All estimators are linear combinations of actual sample means.

\begin{lemma}[Fixed integer allocation]\label{lem:allocation}
For a finite list of nonzero coefficients $a_j$, prices $C_j\geq1$ and second-moment bounds $V_j>0$, let $S_0=\sum_j|a_j|\sqrt{C_j V_j}$. Allocate
\begin{equation}\label{eq:allocation}
 L_j=\left\lceil\frac{K_e S_0|a_j|\sqrt{V_j/C_j}}{g^2}\right\rceil.
\end{equation}
For independent fresh observations of these means the weighted sample estimator has variance at most $g^2/K_e$ and cost at most $K_e S_0^2/g^2+\sum_j C_j$. The same variance bound applies to the centered martingale sum when each conditional second moment is bounded by $V_j$.
\end{lemma}
\begin{proof}
For the centered sum, orthogonality of centered independent observations, or of martingale increments, bounds variance by $\sum_j a_j^2 V_j/L_j\leq g^2/K_e$. Rounding each count upward increases cost by at most $C_j$. Summing the unrounded costs gives $K_e S_0^2/g^2$.
\end{proof}

For the harmonics, $|a_j|=O(j^{-2})$, $C_j=O(j^\alpha)$, $V_j\leq Cjd$. For the penalty, $|a_j|=O(1/(Rj))$, $C_j=O(j^\alpha)$, $V_j=1$; the $f$ term contributes a fixed constant. Since $n\asymp R$, summation yields
\begin{equation}\label{eq:weighted}
 S_0\leq C\left[1+\sqrt d R^{(\alpha-1)/2}+N^{\alpha/2}/R\right]\leq C[1+N^{\alpha/2}/R].
\end{equation}
The first sum uses $\sum_{j\leq n}j^{(\alpha-3)/2}=O(n^{(\alpha-1)/2})$; the second uses $\sum_{j\leq N+2}j^{\alpha/2-1}=O(N^{\alpha/2})$. The final bound follows from $dR^{\alpha-1}=O(1)$. With $K_e\geq192/e$, Chebyshev gives centered error at most $g/8$ with probability at least $1-e/3$ conditional on a successful continuing screen history, for the fixed true law. In the ideal case the predictable bias is zero. The threshold $g/2$ separates \eqref{eq:separation}. The schedule can collect all blocks with predetermined times and counts; the screen only selects the final decision branch and unused data may be ignored. The maximum time is $O(R)$ and the full cost is bounded by
\begin{equation}\label{eq:cost}
 C\left[\delta^{-2}+\frac{1+N^\alpha/R^2}{\delta^2 h^2}+R^{\alpha+1}\right].
\end{equation}
The rounding term satisfies $\delta^2R^{\alpha+1}=\tau^2R^{\alpha-1}=O(\tau)$, so it is absorbed even in the baseline scale. On the lower side $N\asymp R^{2/\alpha}$, and $N^\alpha/R^2=O(1)$; \eqref{eq:cost} becomes $O(\delta^{-2}h^{-2})$. On the upper side $h\asymp N/R$ and $N\gtrsim R^{2/\alpha}$, so $(R/N)^2\lesssim N^{\alpha-2}$. The same cost is $O(\delta^{-2}N^{\alpha-2})$. The total risk is at most $2e/3\leq e$. This proves the upper half of Theorem~\ref{thm:main} and completes its proof.

\section{Expected budgets and small conditional mean bias}\label{sec:ext}
\begin{corollary}[Uniform expected budget]\label{cor:expected}
Let $E_e$ be the infimum of the maximum of expected total cost over both hypotheses, under the same uniform risk bound. For fixed $0<\zeta<1/2-e$,
\begin{equation}\label{eq:expected}
 \zeta B_{e+\zeta}\leq E_e\leq B_e.
\end{equation}
Consequently the orders in \eqref{eq:main} hold for $E_e$ as well.
\end{corollary}
\begin{proof}
Any pathwise policy is eligible for an expected budget. Conversely, truncate an expected-budget policy of bound $B$ before the first action that would exceed $B/\zeta$ and return an arbitrary decision if truncated. For $B>0$, the event of truncation is contained in the event that the original cost exceeds $B/\zeta$, which has probability at most $\zeta$ by Markov under each law. This gives a pathwise bound at risk $e+\zeta$; taking infima proves the claim (a zero-cost policy cannot meet $e<1/2$). The fixed-risk constants may change. No equivalence of finite optimal constants or prior-average budget is asserted.
\end{proof}

\begin{corollary}[Sufficient conditional-bias tolerance]\label{cor:bias}
Replace \eqref{eq:oracle} by arbitrary binary conditional kernels whose means differ from the nominal means by at most $\beta$ for every legal history and action, uniformly over the unknown law. The perturbation can depend on history. The cost and hypotheses are unchanged, and the risk is required uniformly over these kernels. There is a sufficiently small fixed $k_0>0$ such that
\begin{equation}\label{eq:bias}
 \beta\leq k_0\delta h
\end{equation}
preserves both minimax budget orders in \eqref{eq:main}, with a deterministic schedule.
\end{corollary}
\begin{proof}
For the time-one screen the centered increments have conditional variance at most one, and predictable bias in the sample mean is at most $\beta$. Increase the fixed count constant so that the centered error is at most $\delta/8$ except with probability $e/3$. Since $h\leq1$ throughout the chosen neighborhood for large $R$, take $k_0\leq1/8$ so that $\beta\leq\delta/8$. The total screen deviation is then at most $\delta/4$. The same successful-screen bound and continuing-law constraints \eqref{eq:screen} apply. For each harmonic $X_j$, the conditional mean error is at most $\beta$, and $X_j^2=2X_j$ makes its conditional second moment at most the nominal bound plus $2\beta$. This is absorbed in $C\min(1,jd)$ because $\beta=O(\delta)$ and $d\geq\delta$. Ordinary shots retain second moment one.

The sum of absolute coefficients of $G$ in actual observations is bounded by $1+2/\pi+O(\log(N+2)/R)=O(1)$, using the telescoping sum in \eqref{eq:Q}, $A_s=O(1/R)$ and Lemma~\ref{lem:W}. Write the deviation from the nominal expectation as a sum of centered increments plus the weighted average of the actual conditional-mean deviations from the nominal means. The latter predictable drift is bounded by $C\beta$ on every history, without assuming that the bias is constant or independent. With $g=\delta h/2048$, choose $k_0\leq 1/(16384 C)$ so the drift is at most $g/8$. Center each shot by its actual conditional mean, not by the nominal mean. The resulting weighted increments are martingale differences, so Lemma~\ref{lem:allocation} with larger fixed $K_e$ gives centered error at most $g/8$ except with probability $e/3$, conditional on any successful continuing screen history under the fixed law. The combined deviation from the nominal $\E G$ is at most $g/4$. The same threshold and price order apply. The ideal kernels form a submodel, hence the lower bounds remain valid for uniform robust testing.
\end{proof}

At equality this sufficient tolerance is $\beta\leq k_0\delta R^{-q}$; for $\alpha=4$, $\tau\asymp\delta^{3/4}$ the scale is $\delta^{9/8}$. Absolute timing and phase errors obeying $|\Delta t|+|\Delta\phi|\leq\beta$ are a sufficient example because $|x|\leq1$ and cosine is Lipschitz. This does not bound a common unknown fractional clock error without a corresponding absolute-error estimate over the $O(R)$ schedule. No necessary noise threshold or general nonideal-visibility conclusion is claimed.

\section{Discussion and limitations}\label{sec:scope}
The critical-layer result resolves the equality and shrinking-slack orders left open in the approved local P2 manuscript \cite{p2}. Its distinctive mechanisms are the small first-moment defect in a single all-action hard pair and the endpoint alignment of a resonance tail, followed by a separate ordinary-frequency penalty. The two scales $n\asymp R$ and $N\asymp R^{2/\alpha}$ at equality are needed for the constructed upper bound; we do not assert uniqueness of an optimal observation schedule. The root uniqueness concerns the specified scaling integral, not an optimization over all experimental designs.

Fourier expectation measurements and filtering arise in ground-state energy estimation \cite{lintong,wang,kiss}; cost-aware filtered phase estimation also studies overlap, postselection and implementation cost \cite{fqpe}. Those objectives concern energy estimation or coherent state preparation rather than classifying an arbitrary bounded spectral probability law into the two composite classes \eqref{eq:hyp}. Controlled sensing treats adaptive and open-loop policies \cite{controlled}, including sequential designs with nonuniform control costs and controlled Markovian observations \cite{controlcost}. Nonuniform observation prices and cost-aware spectral filters are therefore not new in themselves. Here the candidate distinctive result is the explicit shrinking geometric width and matching fixed-risk minimax orders for these particular composite classes and binary Fourier prices. These comparisons motivate the present oracle but do not identify its price model with coherent query complexity, circuit depth, or physical hardware. The classical sine series, Fej\'er kernel, Hellinger loss, and midpoint estimate are not claimed as new. The quantitative exact-repair construction and the affinity lemma are inherited from \cite{p2} and reproduced here for completeness. The present manuscript makes no exhaustive priority claim. The regime $\alpha>6$, finite limiting optimal constants, joint $e\to0$ limits, necessary bias thresholds, and general visibility or time caps are outside the theorem.

\paragraph{Verification status.} This manuscript is based on the pinned local R20--R22 derivations, the R24 internal review, the R25 revision, the R26 internal rereview, and the R27 release candidate. The P2 lower-bound argument is reproduced with the model hypotheses stated explicitly. Finite rational regression checks accompany the research record; they do not replace the analytic proofs, constitute formal verification, or establish independent peer review. External priority remains unverified. No experiments are reported. The posted P1/P2 papers are not revised by this work; remote source identity with the approved local P2 archive has not been established.

\appendix
\section{An explicit sufficient local-domain threshold}\label{app:threshold}
The unspecified local threshold in Section~\ref{sec:model} can be chosen explicitly for the order bounds, although the multiplicative budget constants still depend on the fixed parameters. Write $h_0=R^{-q}$, $\rho=2^{-25}$ and
\begin{equation}\label{eq:Rstar}
 \lambda=\alpha-1-3q=\frac{\alpha^2-4\alpha+6}{\alpha}>0,\qquad
 R_* =\max\{2^{30},2^{25/q},\max(1,M)^{1/\lambda}\}.
\end{equation}
For fixed $2<\alpha\leq6$, $0<e<1/2$ and $M>0$, the comparisons in Theorem~\ref{thm:main} hold throughout the domain
\[
 R\geq R_*,\qquad |c-1/2|\leq\rho,\qquad 0<\tau\leq M R^{-(\alpha-1)},\qquad \delta=\tau/R.
\]
This is a sufficient real-valued threshold, not a claim of a smallest threshold or of a practical finite-shot budget.

Indeed, these conditions give $R\geq2^{30}$, $h_0\leq\rho$ and $\tau\leq h_0^3$. Since $q\leq2/3$, we have $Rh_0=R^{2/\alpha}\geq1024$. Also $c\in[1/4,3/4]$, $s=c/R$, $r=(1-s)/3\in[1/4,1/3]$, $\delta\leq1/128$, and $\tau<1/2$. For the incomplete repair in Lemmas~\ref{lem:pair} and~\ref{lem:loss}, the choice reduces to $u=\max(h_0,4d_-)$: $u\leq4\rho<1/4$, $uR\geq1024$, $c\geq1/2-u/4$, and $\tau\leq u^3$. In particular $z=u\tau/64<1$, $L\leq1/16$, and $\delta,S\leq L$. The term $(uR)^{-(\alpha-2)}\leq u^2$, since $u^\alpha R^{\alpha-2}\geq1$; the remaining terms of \eqref{eq:J} are also $O(u^2)$. For the exact branch with $d_+\geq h_0$, $u=d_+\leq\rho$ and $uR\geq1024$. Here the ratio of the padding term to the first term is bounded by $MR^{-1}u^{\alpha-3}\leq M$. For $\alpha\geq3$ use $u\leq1$; for $2<\alpha<3$ use $u\geq h_0$ and $-1+q(3-\alpha)<0$. These bounds suffice for the lower orders without an additional eventual-absorption condition.

For the detector choose $N$ as in \eqref{eq:N}. In the lower branch $N/R\leq h_0+1/R$. In the upper branch $N/R\leq32768\max(h_0,d_+)+1/R$. Both give
\[
 Ns\leq(3/4)(32768+1)\rho<1/256.
\] The alignment requirement $R\geq1344$ holds. The error in Lemma~\ref{lem:gap} satisfies
\begin{align*}
 \mathcal E/h_0&\leq7h_0^2+58h_0^5/R^2+66h_0^2/R^2+1203930 R^{-2+q}\\
 &\leq73\rho^2+58\rho^5+1203930/2^{40}<2^{-19}<1/2048.
\end{align*}
Thus $\mathcal E\leq N/(2048R)$, since $N/R\geq h_0$. On the lower side $8d_-+N/(2048R)\geq h/2048$. On the upper side $d_+\leq N/(32768R)$ gives $-14d_++N/(2048R)\geq N/(16384R)\geq2h$. These are the gap comparisons leading to \eqref{eq:separation}. The allocation uses $dR^{\alpha-1}\leq2M$ and $\delta^2R^{\alpha+1}\leq M\tau$, so its order estimates require no further unspecified lower bound on $R$. The multiplicative constants in the budget still depend on fixed $\alpha,e,M$; the threshold is not uniform as $\alpha\downarrow2$. For example, $R_*=2^{50}$ for $\alpha=4$ and $M\leq1$, illustrating the conservatism of this sufficient condition.

\clearpage
\section*{Declarations}
\paragraph{Funding and competing interests.} The author declares no funding for this work and no competing interests.
\paragraph{AI assistance and verification.} This manuscript is primarily AI-generated, using ChatGPT for research development, mathematical derivations, proof construction, drafting and revision, and Python for computational regression checks. The author has reviewed the manuscript, understands some parts of the proofs, and considers its claims and proofs reasonably correct to the best of the author's knowledge. Internal AI-assisted review and finite computational checks do not constitute independent peer review or formal verification. No physical experiments are reported.
\paragraph{License.} The intended release license is \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.

\end{document}